\documentclass[11pt]{article}
\pdftrailerid{}
\immediate\pdfobj stream attr {/Type /Metadata /Subtype /XML} {\pdfunescapehex{3c3f787061636b657420626567696e3d22efbbbf222069643d2257354d304d7043656869487a7265537a4e54637a6b633964223f3e0a3c783a786d706d65746120786d6c6e733a783d2261646f62653a6e733a6d6574612f223e3c7264663a52444620786d6c6e733a7264663d22687474703a2f2f7777772e77332e6f72672f313939392f30322f32322d7264662d73796e7461782d6e7323223e3c7264663a4465736372697074696f6e207264663a61626f75743d222220786d6c6e733a64633d22687474703a2f2f7075726c2e6f72672f64632f656c656d656e74732f312e312f2220786d6c6e733a786d703d22687474703a2f2f6e732e61646f62652e636f6d2f7861702f312e302f2220786d6c6e733a707269736d3d22687474703a2f2f707269736d7374616e646172642e6f72672f6e616d657370616365732f62617369632f322e302f2220786d6c6e733a786d704d4d3d22687474703a2f2f6e732e61646f62652e636f6d2f7861702f312e302f6d6d2f223e0a3c64633a7469746c653e3c7264663a416c743e3c7264663a6c6920786d6c3a6c616e673d22782d64656661756c74223e4265796f6e642052616e646f6d2047656e65726174696f6e3a2053656c656374696f6e2c20576569676874696e672c20616e64205472616e73706f727420696e2051756164726174696320436861726163746572204f62737472756374696f6e733c2f7264663a6c693e3c2f7264663a416c743e3c2f64633a7469746c653e3c64633a63726561746f723e3c7264663a5365713e3c7264663a6c693e4a757374696e2043616e646c65723c2f7264663a6c693e3c2f7264663a5365713e3c2f64633a63726561746f723e3c64633a6964656e7469666965723e31302e353238312f7a656e6f646f2e32353037393438373c2f64633a6964656e7469666965723e3c707269736d3a646f693e31302e353238312f7a656e6f646f2e32353037393438373c2f707269736d3a646f693e3c786d704d4d3a56657273696f6e49443e312e303c2f786d704d4d3a56657273696f6e49443e3c786d703a437265617465446174653e323032362d31322d31313c2f786d703a437265617465446174653e3c64633a7269676874733e3c7264663a416c743e3c7264663a6c6920786d6c3a6c616e673d22782d64656661756c74223e436f707972696768742032303236204a757374696e2043616e646c65722e20434320425920342e302e3c2f7264663a6c693e3c2f7264663a416c743e3c2f64633a7269676874733e3c2f7264663a4465736372697074696f6e3e3c2f7264663a5244463e3c2f783a786d706d6574613e3c3f787061636b657420656e643d2277223f3e}}
\pdfcatalog{/Metadata \the\pdflastobj\space 0 R}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,tabularx,longtable,array,geometry,microtype,graphicx,xcolor,fancyhdr,xurl,hyperref,caption}
\definecolor{ink}{HTML}{183345}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdfauthor={Justin Candler},pdftitle={Beyond Random Generation: Selection, Weighting, and Transport in Quadratic Character Obstructions},pdfsubject={Preprint, version 1.0},pdfkeywords={Dirichlet characters, finite abelian groups, reproducible computation}}
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newcommand{\Z}{\mathbb Z}\newcommand{\F}{\mathbb F}\newcommand{\U}{\mathrm U}\newcommand{\one}{\mathbf{1}}
\newcommand{\run}[1]{\href{https://github.com/nousentllc/riemann-hypothesis/actions/runs/#1}{\texttt{#1}}}
\newcommand{\src}[2]{\href{https://github.com/nousentllc/riemann-hypothesis/blob/6e47bb2532619acfaf7814e3e7153d6a4c905f36/research/uriel/experiments/fm06-dirichlet-grh/#1}{#2}}
\newcommand{\status}{\begin{center}\small Preprint, version 1.0\end{center}}
\newcommand{\authors}{Justin Candler\\Nous Enterprises LLC\\\small\href{https://orcid.org/0009-0000-8579-5495}{ORCID 0009-0000-8579-5495}}

\title{\textbf{Beyond Random Generation}\\[6pt]\large Selection, weighting, and transport in quadratic character obstructions}
\author{\authors}\date{11 December 2026}
\begin{document}\maketitle\status
\begin{abstract}
At cutoff 97, exactly 190 moduli through $10^9$ have a quadratic character obstruction to generation by small eligible primes. An archived uniform-rank null predicts 3,886.7774. Counting expected character--modulus incidences instead changes that prediction by only 0.1449. We separate the sign distribution among exposed primitive characters from the weight induced by their eligible multiples and test whether empirical survival rates transfer to larger moduli. On $(2\cdot10^9,3\cdot10^9]$, the author-recorded local protocol compares predictions conditional on the exact cutoff-47 population. At the primary cutoff 97, a pooled refit predicts 317.7929 incidences and a magnitude-stratified refit on the same data predicts 366.4485, against 394 observed. Stratification reduces absolute count error by 63.85\% and underpredicts all four nested endpoints. Separate enumeration code recovers every signed character and cutoff-47 cost in the follow-up. Previously represented characters contribute 88.67\% of its prefix incidences. A retrospective split places most of the primary prediction increase among previously absent characters and reveals opposite-signed subgroup errors. The comparison measures calibration of finite arithmetic incidence counts across modulus intervals.
\end{abstract}
\begin{quote}\small\textbf{Scholarly attribution.} Please cite Justin Candler, \emph{Beyond Random Generation: Selection, Weighting, and Transport in Quadratic Character Obstructions}, version 1.0 (2026), \href{https://doi.org/10.5281/zenodo.25079487}{doi:10.5281/zenodo.25079487}, when using the results, methods or data. The supplement gives the preferred citation and the licenses governing reuse.\end{quote}

\textbf{MSC 2020 (provisional):} 11N60, 11A15, 11Y11, 62P99.

\section{Introduction and estimands}
How much of a failed random-generation prediction comes from arithmetic selection, and how much comes from counting the same primitive character at many moduli? The distinction matters when a model calibrated at smaller moduli is transported to a larger interval. We study this question for quadratic character obstructions, for which the finite population can be enumerated through an exact divisibility criterion.

Bach and Huelsbergen model small primes as samples from the unit group and compute generating thresholds using prime-order character ranks \cite[pp.~69--70, 75--77]{bh}. Here the target is the number of quadratic character--modulus incidences that survive a cutoff, conditional on an observed prefix. Other work studies averages of least character nonresidues \cite{mp}. The latter average is a different functional from the maximum of least witnesses over proper subgroup obstructions at a fixed modulus. This study therefore does not treat a mean character nonresidue result as a prediction of the entire unit-generation tail.

We investigate a finite, deterministic population. For integers $n\ge3$ and real $y\ge2$, define $\U_n=(\Z/n\Z)^\times$ and $H_y(n)$ as the subgroup generated by primes $p\le y$ not dividing $n$. Define $G(n)$ to be the least $y$ for which $H_y(n)=\U_n$. A quadratic obstruction is a nontrivial homomorphism from $\U_n$ to $\{\pm1\}$ trivial on $H_y(n)$. Its existence implies $G(n)>y$, but the absence of a quadratic obstruction alone does not imply generation: odd-order annihilators remain possible. This distinction is necessary when interpreting the observed tail. We reserve the word witness here for an obstructing character, not a prime outside a subgroup.

\begin{definition}[Three finite-population counts]
For an integer interval $I=[A,B]$ with $3\le A\le B$ and a cutoff $y$, let $\mathcal{S}_y(I)$ be the set of pairs $(D,n)$ with $D\ne1$ a signed fundamental discriminant and $n\in I$ such that the primitive quadratic character of $D$ inflates to an obstruction modulo $n$. The primitive-character count is $K_y(I)$, the size of the projection onto the signed discriminant $D$; the witness-incidence count is $W_y(I)=|\mathcal{S}_y(I)|$; the distinct obstructed-modulus count is $N_y(I)$, the size of the projection onto $n$.
\end{definition}
For an exact-order-two character, the primitive inducer is unique. Thus the incidence definition counts each nontrivial annihilator once at its modulus. Different signed discriminants can have the same numerical conductor $|D|$; for example, $8$ and $-8$ define different primitive quadratic characters of conductor 8. Accordingly, $K_y$ counts characters rather than distinct absolute conductor values. The archived CSV field named \texttt{conductors} uses this character-count convention; its name is preserved to keep the frozen bytes unchanged. In general $W_y(I)\ge N_y(I)$, with equality only when every obstructed modulus has exactly one such annihilator. The data at cutoff 97 have that equality; the cutoff-47 data do not. We report which estimand every model predicts.

\begin{table}[htbp]\centering\small
\begin{tabularx}{\linewidth}{l l X}\toprule
Population & Modulus interval & Role in the analysis\\\midrule
Training & $[3,10^8]$ & Legacy survival-rate estimation\\
Retrospective & $(10^8,10^9]$ & Already observed comparison population\\
Original holdout & $(10^9,2\cdot10^9]$ & First transport test; subsequently available for refitting\\
Follow-up & $(2\cdot10^9,3\cdot10^9]$ & Evaluation of the frozen pooled and magnitude-stratified refits\\\bottomrule
\end{tabularx}
\caption{Population roles. The pooled refit and magnitude model use the first three disjoint modulus intervals. The follow-up outcomes are excluded from their fitted rates. Disjoint moduli can nevertheless share primitive characters.}\label{tab:domains}
\end{table}

The contribution is a measured decomposition and a reproducible finite prediction comparison. The character correspondence, rank count and change-of-measure identities are classical ingredients, not new general theorems. Historical rank-null results are identified as such; the exact counts and the predictive calculations distributed with this manuscript were reexecuted during the retrospective review. The review's additional character-overlap diagnostic is reported separately from the original frozen endpoints.

\section{Inverse costs and deterministic survival}
For a signed fundamental discriminant $D\ne1$ define
\[
 C_y(D)=|D|\prod_{p\le y,\,(D/p)=-1}p.
\]
An obstruction from $D$ occurs modulo $n$ if and only if $C_y(D)\mid n$: inflation requires $|D|\mid n$, and each prime with negative character value must be excluded by divisibility of $n$. Every remaining eligible prime has value 1. The signed discriminant--character correspondence and the general prime-order cost identity are classical ingredients \cite{dav,w03,w07}. They support exact enumeration of the pair population without simulating random character signs. For a finite interval, one has the exact sum
\[
 W_y([A,B])=\sum_D\left(\left\lfloor\frac B{C_y(D)}\right\rfloor-\left\lfloor\frac{A-1}{C_y(D)}\right\rfloor\right),
\]
where only costs at most $B$ can contribute. The corresponding union of the sets of multiples gives $N_y$. In particular an individual primitive character can contribute many incidences. Its sign at a new prime is shared by all of those incidences, so treating them as independent Bernoulli replicates is not justified.

The support shrinks monotonically with $y$. If $p$ is the next prime, then $C_p(D)=pC_y(D)$ when $(D/p)=-1$ and is unchanged otherwise. A prime already dividing $|D|$ is ineligible in every multiple; it has symbol zero. For $p\nmid D$ not already present in the suppression product, only those multiples of $C_y(D)$ divisible by $p$ survive a negative sign. This establishes the deterministic transition law needed for an exact comparison to a conditional fair-coin null. The statistical code included here enumerates quadratic characters only. It does not certify generation in the full unit group when odd-order obstructions are possible. The 10 December review reexecuted this bounded quadratic enumeration; the earlier all-order campaign and the full-domain rank-null calculation remain archived evidence. Appendix~\ref{app:reproduction} separates those verification scopes.
\section{Model construction and historical empirical results}
\subsection{Exact conditional null at fixed modulus}
For quadratic characters, let $r_2(n)=\dim_{\F_2}\U_n/\U_n^2$. From CRT,
\[
 r_2(n)=\#\{p\mid n:p\text{ odd}\}+\begin{cases}0&v_2(n)\le1,\\1&v_2(n)=2,\\2&v_2(n)\ge3.\end{cases}
\]
There are $k=\pi(y)-s_y(n)$ eligible primes, where $s_y(n)$ counts prime divisors of $n$ not exceeding $y$. Under the conditional model of independent uniform samples in $\F_2^{r_2(n)}$, the probability of full span is
\[
 p_{\rm full}(r,k)=\begin{cases}\prod_{i=0}^{r-1}(1-2^{i-k})&k\ge r,\\0&k<r.\end{cases}
\]
This is obtained by counting full-row-rank $r\times k$ binary matrices: choose the $r$ independent rows in order, giving $(2^k-1)(2^k-2)\cdots(2^k-2^{r-1})$ out of $2^{rk}$ matrices. Each nonzero dual vector survives with probability $2^{-k}$, so the expected witness count is $(2^r-1)2^{-k}$. Each distinct pair of nonzero dual vectors is linearly independent over $\F_2$, giving pair-survival probability $2^{-2k}$ and expected unordered-pair count $\mathbb E[X(X-1)]/2=\binom{2^r-1}2 2^{-2k}$, where $X$ counts the surviving nonzero functionals.

Summing the failure probability over moduli produces an expected number of obstructed moduli without requiring independence between moduli. Summing expected witnesses produces a different estimand; the difference can be assessed by the pair count. Neither calculation treats actual primes or residue symbols as random conditional on a fixed $n$ in the deterministic census. It is a diagnostic null whose adequacy is an empirical question.

\subsection{Finite census and the retrospective discrepancy}
The cutoff-47 quadratic census through $10^9$ reports 180,032 primitive characters, 1,257,826 distinct obstructed moduli and 1,274,194 character/modulus incidences. At cutoff 97 the monotone cost update yields 75 surviving primitive characters and 190 distinct obstructed moduli with 190 witnesses. The archived full-domain M0 rank census aggregates 999,999,998 moduli and was checked against 31,998 bounded factorization controls. M0 predicts 3,886.7774047778144 obstructed moduli, over 20 times the actual count. Its expected witness count, 3,886.9223154187202, is only 0.1449106409058 larger \cite{w08,w04}. The discrepancy is not principally a union-versus-incidence artifact. Nor is it explained by an incorrect number of quadratic coordinates, because the null uses actual rank counts and actual eligible-prime exclusions. It does not follow that the null fails in every range, or that the historical conjectured asymptotic order is false.

The modulus-level M1 rank calculation conditions on the actual surviving annihilator subspace at a prefix $t$. If its dimension is $d$, the same null formula can be applied to independent uniform hypothetical future restrictions in dimension $d$. At $y=97$, conditioning on $t=47$ gives roughly 1,494.1366 expected obstructed moduli; the result falls to 351 at $t=89$, and 190 at the fully observed prefix $t=97$. The improved fit from using more actual prefix information is descriptive. At the final cutoff it is tautological. The reduction in absolute prediction error cannot be assigned a causal fraction to a mechanism.

\subsection{Frozen transport experiment}
The original transport protocol fixed a disjoint holdout $(10^9,2\cdot10^9]$, a cutoff-47 support, and evaluation cutoffs 67, 79, 97 and 113 before testing. M2 estimates the per-prime conditional survival probabilities from moduli through $10^8$ with add-one smoothing, $\widehat h_p=(h_p+1)/(e_p+2)$, where $h_p$ counts eligible surviving incidences and $e_p$ eligible exposure incidences. The transport tables use the corresponding M1 \emph{incidence} expectation. For a candidate pair $(D,n)$ surviving cutoff 47, M1 multiplies factors of $1/2$ for subsequent eligible primes, M2 multiplies the estimated $\widehat h_p$, and a prime dividing $n$ contributes a factor 1. The sum over the observed prefix population predicts \emph{witness incidences}, not necessarily distinct moduli. At the primary endpoint the observed values happen to coincide.

\begin{table}[htbp]\centering\small
\begin{tabular}{lrrr}\toprule
Domain at cutoff 97 & M1 & M2 & Actual incidences\\\midrule
Retrospective $(10^8,10^9]$&1,395.3447&89.6210&185\\
Prospective $(10^9,2\cdot10^9]$&1,812.9766&117.3314&330\\\bottomrule
\end{tabular}
\caption{Frozen prefix-model incidence predictions from \cite{w08,w10}. Model values are approximations; observed counts are exact within the reported census.}\label{tab:stats}
\end{table}
The holdout contains 363,830 primitive characters and 1,527,357 incidences at cutoff 47. At cutoff 97, the absolute error drops from 1,482.9766 to 212.6686, an 85.65934\% reduction. Relative to the observed 330, M1 predicts about 5.494 times the count, whereas M2 predicts only 0.356 times. M2 improves absolute error at all four frozen cutoffs but underpredicts at each. At cutoff 113 only three witnesses remain, and training exposures at 107, 109 and 113 were zero, making the smoothed extrapolation particularly fragile. The alternate wheel ending at 13 reproduced the holdout output byte for byte on the same GNU/Linux host; it is a configuration cross-check, not a separate laboratory replication \cite{w10}.

\subsection{A decomposition that discriminates mechanisms}
The discrepancy may arise from three compatible effects: conditional residue selection, multiplicity weighting of primitive characters by their admissible multiples, and domain-dependent survivor mixture. The current study establishes finite aggregate deviation and a transport failure, not the causal fractions of those effects. It is possible, however, to design an exact finite-population decomposition before seeking a further statistical model.

For a discriminant with cutoff-$t$ cost $C_t(D)$ let $w(D)$ count multiples in a domain $[A,B]$. For the next prime $p>t$ not dividing $D$, no earlier suppression factor equals $p$. Eligible exposure is
\[
 e(D)=w(D)-\left(\left\lfloor B/(pC_t(D))\right\rfloor-
                    \left\lfloor (A-1)/(pC_t(D))\right\rfloor\right).
\]
For eligible incidences the survival sign is $h(D)=\one_{(D/p)=1}$. When $\sum_D e(D)>0$, let $\mathcal D=\{D:e(D)>0\}$ and take uniform averages over this nonempty character population. The actual incidence-weighted survival rate is
\[
 R_e=\frac{\sum_D e(D)h(D)}{\sum_D e(D)}
 =\bar h+\frac{\operatorname{Cov}_{\mathcal D}(e,h)}{\bar e}.
\]
The identity separates the unweighted sign deviation of exposed primitive characters from the reweighting caused by incidence multiplicities. For strata $j$ with support in both domains, write $R^{(d)}=\sum_j \alpha_j^{(d)}R_j^{(d)}$. The difference between two domains admits the exact decomposition
\[
 R^{(2)}-R^{(1)}=\sum_j(\alpha_j^{(2)}-\alpha_j^{(1)})R_j^{(1)}
       +\sum_j\alpha_j^{(2)}(R_j^{(2)}-R_j^{(1)}).
\]
Unmatched strata must be reported separately or grouped prospectively; their counterfactual rates are not identified. The following sections execute this analysis on the previously observed populations. Candidate strata include discriminant sign, magnitude, cost, suppression count and two-primary conductor. It can distinguish population mixture changes from within-stratum deviations, while recognizing that the strata themselves may encode selection. A frozen subsequent holdout is needed after model selection; Section~\ref{sec:followup} reports the locally frozen follow-up.

\section{What the discrepancy does and does not establish}
\subsection{Union error is too small to explain the null discrepancy}
For each $n$ let $X_n$ count its surviving nonzero quadratic annihilators in the random-rank model. For any nonnegative integer $X$, $0\le X-\one_{X>0}\le\binom X2$. Thus
\[
 0\le\sum_n\mathbb E X_n-\sum_n\Pr(X_n>0)\le\sum_n\mathbb E\binom{X_n}{2}.
\]
This inequality needs no independence across moduli. The reported M0 difference $0.1449106409058$ between its incidence and distinct-modulus expectations is tiny compared with the approximately 3,696.78 gap between the predicted and observed number of obstructed moduli. This is evidence against explaining the M0 miss as a confusion between union counts and incidence counts, though not a statement about the cause of conditional residue bias. The observed equality of $W$ and $N$ at 97 also makes the distinction immaterial to that particular actual endpoint. It is not immaterial to the training population or every evaluation endpoint.

The null model uses observed rank and eligible-prime counts, so its failure is not merely the error of treating a large modulus as a uniformly random group of fixed size. On the other hand, its rank distribution does not capture arithmetic dependence in residue signs, in the population of primitive characters or in the selection of survivors. The comparison is meaningful as a model diagnostic. No standard error for the deterministic census is needed; a stochastic significance test would require a specified joint null across the moduli, including shared primitive characters and arithmetic dependence. Without that joint model, we report a finite discrepancy and no $p$-value.

\subsection{Conditional prediction and calibration transport}
The frozen-prefix comparisons clarify two distinct phenomena. First, replacing the initial null by the actual cutoff-47 population changes the estimand to predictions conditional on a large amount of arithmetic structure. It is expected that conditioning closer to the endpoint can make an endpoint prediction more accurate; at the fully observed endpoint prediction is no longer a meaningful out-of-sample test. Second, estimating sign survival rates from lower moduli improves the held-out incidence count, yet the calibrated predictor errs in the opposite direction. Improvement in absolute error is not synonymous with calibration.

\begin{table}[htbp]\centering\small
\begin{tabular}{lrrr}\toprule
Quantity & Training & Retrospective upper & Prospective holdout\\\midrule
Eligible survival at 71 &919/3692&18093/54829&25946/73303\\
As percent &24.89&33.00&35.40\\
Eligible survival at 97 &5/35&183/663&320/1020\\
As percent &14.29&27.60&31.37\\\bottomrule
\end{tabular}
\caption{Historical eligible-incidence survival at two selected primes \cite{w10}. Domains: training through $10^8$; retrospective upper $(10^8,10^9]$; prospective $(10^9,2\cdot10^9]$. Each rate is conditional on the observed preceding support and excludes automatically surviving ineligible incidences. The ratios are not independent Bernoulli samples.}\label{tab:rates}
\end{table}
The increasing rates in Table~\ref{tab:rates} are consistent with domain shift in the survivor population. They do not establish whether the change comes from unweighted primitive-character signs, incidence reweighting or the composition of discriminant strata. In particular the extremely sparse training exposure at 97 (35 eligible incidences) gives a noisy empirical ratio in a model-based sense even though its finite count is exact. Add-one smoothing avoids zeros but does not solve selection or transport failure. At 107, 109 and 113 the training exposure is zero, so the smoothed model uses its default $1/2$ rather than an estimated domain-specific rate.

\begin{table}[htbp]\centering\small
\begin{tabular}{rrrrr}\toprule
Cutoff & Observed & Fair-bit M1 & Legacy M2 & Error reduction\\\midrule
67 & 74,573 & 104,871.5000 & 66,564.0218 & 73.57\%\\
79 & 5,002 & 13,862.6484 & 2,493.6999 & 71.69\%\\
97 & 330 & 1,812.9766 & 117.3314 & 85.66\%\\
113 & 3 & 60.2415 & 1.9285 & 98.13\%\\
\bottomrule\end{tabular}
\caption{Original holdout $(10^9,2\cdot10^9]$: all specified incidence endpoints, recovered from the pinned original receipts. M2 underpredicts each. Relative reductions use absolute count error, not a sampling significance measure; only three incidences survive at 113.}\label{tab:errors}
\end{table}

\section{Exact identities for selective survival}
\label{sec:finitepop}
The following identities distinguish changes in the selected character population from changes induced by the counting measure. The exact enumeration is not a sample from an unknown distribution: for the stated domains, each eligible primitive character/modulus incidence is an integer object that is either present or absent. The statistical assumptions enter when a model is used to predict an unobserved population, not when that population is counted. This distinction permits an exact decomposition of selection and weighting before imposing any probabilistic generative model.

\subsection{Null moments and the finite rank identity}
For a finite abelian unit group let $V=U_n/U_n^2\cong\F_2^r$. Under M0, conditional on $r$ and on the number $k$ of eligible primes, model their images as independent uniform vectors in $V$. The number of surjective linear maps $\F_2^k\to V$ is $\prod_{j=0}^{r-1}(2^k-2^j)$ if $k\ge r$, since the rows of the associated $r\times k$ matrix must be independent. Dividing by $2^{rk}$ gives the full-span probability used in the original null. Equivalently, the surviving annihilator space is the kernel of the transpose of the matrix. If its dimension is $d$, there are exactly $2^d-1$ nonzero functionals surviving. In the actual arithmetic group the same identity holds deterministically with the actual coordinate images. This separates the finite group rank calculation from the independence assumption.

For a fixed nonzero functional $v$ on $V$, $v(X)=0$ for half of the uniformly sampled vectors, so the probability it annihilates all $k$ samples is $2^{-k}$. Distinct nonzero functionals $v,w$ over $\F_2$ are linearly independent. Their simultaneous annihilation probability is $2^{-2k}$. The second factorial moment counts ordered pairs and is twice the unordered-pair expectation in Section~3.1. These moment calculations require only the stated one- and two-functional probabilities. Three or more functionals can be linearly dependent; for example $v+w$ is determined by $v$ and $w$. An independent-Bernoulli model for all characters would not preserve this algebraic constraint. The M0 null is conditional on the rank and eligible-prime count at each modulus, not a joint model across moduli. Its expected number of distinct obstructed moduli is obtained by summing the per-modulus failure probability. Its expected incidence count is a different sum. The two expectations can be compared with the exact finite counts without any independence assumption across moduli. The union bound and the pair-moment correction in the earlier section show that these estimands are close at the particular sparse tail in the archived census, but their equality at an observed endpoint is not a general theorem.

\subsection{A deterministic transition equation for the obstruction population}
Write $C_t(D)$ for the cost of primitive discriminant $D$ at prefix cutoff $t$. Let $p$ be the next prime. If $p\mid D$, all multiples of $C_t(D)$ already contain $p$ and are ineligible. If $p\nmid D$ and $(D/p)=1$, the cost does not change. If $(D/p)=-1$, then $C_p(D)=p C_t(D)$ because $p$ was not a prior suppression factor. It follows that
\[
 W_{A,B}(p)=W_{A,B}(t)-E_{A,B}(p)+S_{A,B}(p),
\]
where $W$ is the number of all incidences, $E=\sum_D e(D)$ is the eligible exposure at this step, and $S=\sum_D e(D)h(D)$ is the number of surviving eligible incidences. Ineligible incidences survive automatically. This is a deterministic identity, not a stochastic hazard model. It supplies a strong internal consistency condition for any census: the observed before and after populations must reconcile exactly with the eligible loss. It also avoids treating absence of a character after a prime as an arbitrary failure of the numerical enumerator.

For example, take $D=-35$ and cutoff 13. Its minimal cost is 70, so its incidence multiplicity through 700 is 10. At a later eligible prime with negative sign, the next cost is multiplied by that prime. Only the multiples already containing it survive; the others disappear. A primitive character can therefore contribute many incidences before a sign constraint, yet none or very few afterward. If discriminants with positive signs tend to have larger cost and fewer admissible multiples, incidence-weighted survival can be well below the unweighted fraction of positive signs among exposed characters. That is an arithmetic association arising from the counting measure, not necessarily a strong violation of equidistribution among unselected primitive discriminants.

\subsection{Two sampling measures and an exact covariance identity}
For a fixed domain and step with $E=\sum_D e(D)>0$, let $\mathcal{D}=\{D:e(D)>0\}$. When $E=0$, both rates and their decomposition are undefined. Define the uniform primitive-character measure $\mu(D)=1/|\mathcal D|$ and the eligible-incidence measure $\nu(D)=e(D)/\sum_{D'}e(D')$. Then
\[
 \frac{d\nu}{d\mu}(D)=\frac{e(D)}{\bar e}.
\]
The weighted survival probability is $\mathbb E_\nu h$, whereas the unweighted exposed-character sign rate is $\mathbb E_\mu h$. The difference is the covariance term,
\[
 \mathbb E_\nu h-\mathbb E_\mu h
 =\mathbb E_\mu[(e/\bar e-1)h]=\frac{\operatorname{Cov}_\mu(e,h)}{\bar e}.
\]
An equivalent expression makes the direction especially transparent. Let $u=\mathbb E_\mu h$ and $\bar e_1,\bar e_0$ be mean eligible multiplicities among positive and negative signs, respectively. When both classes are nonempty,
\begin{align*}
 R_e&=\frac{u\bar e_1}{u\bar e_1+(1-u)\bar e_0},\\
 R_e-u&=\frac{u(1-u)(\bar e_1-\bar e_0)}{u\bar e_1+(1-u)\bar e_0}.
\end{align*}
If only one sign class is present, $h$ is constant and the covariance term is zero. The mean multiplicity of the absent class is undefined. This shows that the sign-selection and weighting terms can be observed directly without fitting a regression. When both sign classes are present, $R_e-u<0$ if and only if positive-sign characters have lower mean eligible multiplicity than negative-sign characters. Because the sampling measure has changed, the two rates answer different questions. Comparing $R_e$ to $1/2$ can diagnose the failure of a fair-bit incidence model, but it does not by itself diagnose the unweighted residue distribution in the selected character population. Conversely, a near-half unweighted sign rate can coexist with a considerable incidence-weighted deviation.

The unweighted rate here is conditional on $e>0$, and therefore already depends on selection by the earlier cutoff and the interval. It is not the sign rate over all signed fundamental discriminants of bounded absolute value. The sign-selection term refers to this selected population. A comparison to a classical asymptotic equidistribution theorem must match these conditioning and weighting operations. In particular, removing the incidence weight does not remove earlier selection. The decomposition is descriptive; assigning a causal interpretation to the difference would require additional mathematical structure or an explicitly justified intervention on the counting measure.

\subsection{Population shift and common support}
A second source of discrepancy is the failure of the low-modulus training distribution to represent higher-modulus populations. Suppose a finite partition $J$ of discriminants is chosen by a feature such as sign, magnitude decade, cost decade, two-primary exponent, or number of suppression factors. Write $E_j^{(d)},S_j^{(d)}$ for the eligible and surviving incidences in domain $d$, $\alpha_j^{(d)}=E_j^{(d)}/E^{(d)}$, and $R_j^{(d)}=S_j^{(d)}/E_j^{(d)}$ where $E_j^{(d)}>0$. Assume positive total eligible exposure in each domain. On strata represented in both domains, a symmetric decomposition of the difference in weighted rates is
\begin{align*}
 \alpha_j^{(2)}R_j^{(2)}-\alpha_j^{(1)}R_j^{(1)}
 ={}&\frac{R_j^{(2)}+R_j^{(1)}}2(\alpha_j^{(2)}-\alpha_j^{(1)})\\
 &+\frac{\alpha_j^{(2)}+\alpha_j^{(1)}}2(R_j^{(2)}-R_j^{(1)}).
\end{align*}
Summing yields a mixture component and a within-stratum component. The symmetry avoids choosing one domain's rates as the sole reference. When a stratum is unrepresented in one domain, its counterfactual survival rate is not identified. Rather than inventing a rate, we keep its observed contribution $S_j^{(2)}/E^{(2)}-S_j^{(1)}/E^{(1)}$ as a separate unmatched-support component. All three terms sum exactly to the observed rate shift. Reporting the unmatched exposure mass alongside its contribution is essential, since a very small contribution might arise even if the unsupported population is large.

Different partitions produce different decompositions of the same total difference. They cannot be summed across partitions as if they were disjoint causal pathways. Magnitude decade and cost decade, in particular, may be highly correlated; cost at the current prefix additionally encodes earlier signs. The following empirical analysis reports the marginal partitions separately and uses only the fixed magnitude feature in the subsequent prediction experiment, avoiding future-outcome leakage into the strata used for prediction.

\section{Quadratic census and measured decomposition}
\label{sec:newcensus}
\subsection{Enumeration method and coverage}
We reimplemented signed-discriminant enumeration in C++17 for the three already observed domains: $[3,10^8]$, $(10^8,10^9]$, and $(10^9,2\cdot10^9]$. These computations are exploratory in the sense that the domains and original outcomes were already known; their purpose is to measure the previously uncomputed components, not to claim a new prospective test. The code uses a wheel with modulus $W=16\cdot3\cdot5\cdot7\cdot11\cdot13=240,240$, enumerating both signs and all relevant residue classes. For a positive magnitude $a\equiv r\pmod W$, the partial cost from the wheel primes is $aK(s,r)$. The bound $a\le B/K(s,r)$ is exact; it is necessary for the full cost to lie within the domain cap. The implementation checks the signed fundamental-discriminant condition modulo 16, computes remaining prime signs through cutoff 47, and uses a square-divisibility sieve to test squarefreeness of the relevant magnitude. For positive or negative even $D$, the squarefree test is on $|D|/4$, with the signed congruence handled separately. The principal character $D=1$ is excluded. The sieve marks multiples of prime squares; by unique factorization, an integer is nonsquarefree if and only if one of those squares divides it. Primes through the square root of the maximum magnitude suffice.

At each later prime the program computes the exact exposure by integer floor differences; the new cost is multiplied only when the sign is negative. It checks the deterministic transition equation on every processed primitive character and domain. The aggregate CSV records exposed-character counts, positive sign counts, eligible incidences, surviving eligible incidences, and before/after counts for the entire population and each marginal partition. Five partitions are stored: sign, magnitude decade, cost decade at the preceding cutoff, two-primary level, and suppression count at the preceding cutoff. Each marginal table must sum exactly to the whole-population counts. A Python analysis uses exact rational arithmetic to compute the two-term weighting decomposition and the symmetric mixture/within/unmatched decomposition. The raw integer counts, not the rounded reported rates, are the evidence for all identities. The original bounded direct control at cap 100,000 recovers three cutoff-47 survivors. In the 10 December review, the historical and follow-up censuses were reexecuted with both wheel configurations, ending at 13 and 17; all aggregate integer CSVs matched the archived bytes. A separately written Python route, generating fundamental discriminants from squarefree signed integers and using Euler's criterion for odd-prime signs, agrees with the wheel through $10^6$: 95 primitive characters and 214 incidences survive cutoff 47, and 4 characters and 11 incidences survive cutoff 67. It also recomputes every follow-up endpoint conditional on the full archived prefix. The conditional check can identify erroneous transitions on a supplied prefix. A separate full-cap radicand enumeration in Appendix~\ref{app:reproduction} also tests for omitted prefix characters. Both are internal computational checks of the classical correspondence.

\subsection{Replication of the archived finite census}
The enumeration recovers the historical training and retrospective incidence sum $86,561+1,187,633=1,274,194$ at cutoff 47. The original holdout population contains 363,830 primitive characters and 1,527,357 incidences, matching the archived transport report. At cutoff 97 the respective observed incidence counts are 5, 185 and 330; each equals its distinct-modulus count. At cutoff 67 the equality does not hold: for the historical training domain there are 3,735 incidences but 3,733 distinct moduli, and for the original holdout there are 74,573 incidences but 74,437 distinct moduli. The explicit projection of costs onto distinct multiples verifies these differences. This reinforces the choice of incidence count as the predictive target. It would be incorrect to replace it with the union count throughout the experiment based only on equality at a sparse late cutoff.

\begin{table}[htbp]\centering\small
\begin{tabular}{lrrrr}\toprule
Domain & Cutoff 47 incidences & At 67 & At 79 & At 97\\\midrule
Training &86,561&3,735&133&5\\
Retrospective &1,187,633&55,715&3,269&185\\
Original holdout &1,527,357&74,573&5,002&330\\
Follow-up holdout &1,622,623&80,841&5,676&394\\\bottomrule
\end{tabular}
\caption{Exact incidence enumeration, reexecuted in the retrospective review. The first three domains reproduce previously observed populations; the fourth is the locally frozen follow-up discussed below.}\label{tab:censusnew}
\end{table}

\subsection{Separating sign selection and incidence weights}
\begin{table}[htbp]\centering\small
\begin{tabular}{lrrrrr}\toprule
Domain & Prime & Exposed $K$ & Eligible $E$ & Sign term (pp) & Weighting (pp)\\\midrule
Training & 53 & 16,170 & 84,754 & -3.667 & -3.407 \\
Training & 71 & 759 & 3,692 & -6.917 & -18.191 \\
Training & 97 & 11 & 35 & -22.727 & -12.987 \\
Retrospective & 53 & 176,642 & 1,157,817 & -1.654 & -3.651 \\
Retrospective & 71 & 10,026 & 54,829 & -3.291 & -13.710 \\
Retrospective & 97 & 182 & 663 & -9.341 & -13.058 \\
Holdout 1 & 53 & 357,093 & 1,486,970 & -1.192 & -3.509 \\
Holdout 1 & 71 & 21,260 & 73,303 & -3.330 & -11.274 \\
Holdout 1 & 97 & 430 & 1,020 & -8.140 & -10.488 \\
Holdout 2 & 53 & 446,861 & 1,578,668 & -1.030 & -3.411 \\
Holdout 2 & 71 & 27,156 & 79,417 & -3.045 & -10.612 \\
Holdout 2 & 97 & 568 & 1,168 & -8.275 & -9.020 \\
\bottomrule\end{tabular}
\caption{Exact character-weight decomposition at selected primes. The two last columns sum to the deviation of the weighted survival rate from one half, in percentage points. Rounding is for display; counts and exact rational identities are retained in the data package.}\label{tab:decompnew}
\end{table}

At prime 71 in the original holdout, 9,922 of 21,260 exposed primitive characters have a positive sign. Their unweighted rate is 46.6698\%, but only 25,946 of 73,303 eligible incidences survive, a rate of 35.3955\%. The total deviation from the fair-bit rate is $-14.6045$ percentage points; the unweighted selection term is $-3.3302$ points and the weighting term $-11.2743$ points. Thus most of this particular incidence-rate deviation is mathematically attributable to the change of measure from exposed primitive characters to eligible incidences, rather than the unweighted sign rate. This is a statement about the additive arithmetic decomposition, not a causal fraction of the entire rank-null endpoint error.

At prime 97 in the same holdout, 180 of 430 exposed primitive characters have positive signs, an unweighted rate of 41.8605\%, while the incidence-weighted rate is 320/1020=31.3725\%. Here both components are appreciable: $-8.1395$ percentage points from the unweighted sign term and $-10.4879$ from the weighting term. The mechanisms vary across primes. For example, at prime 89 in the original holdout the unweighted rate is about 43.58\% and the weighted rate about 46.56\%; the weighting term is positive, partially offsetting negative sign selection. A uniform claim that multiplicity always depresses the survival rate would therefore be false. The full prime sequence is retained because the weighting term changes sign across stages.

\begin{figure}[htbp]\centering\includegraphics[width=.98\linewidth]{figures/selection_weighting.pdf}
\caption{Unweighted versus incidence-weighted rates for the original holdout, through prime 97. Their vertical difference is the exact weighting term, while the unweighted curve's deviation from one half is the selected-character sign term.}\label{fig:weight}
\end{figure}

\subsection{Why calibration trained at lower moduli fails to transport}
The measurements show that the decomposition itself shifts. At prime 71 the training incidence rate is 24.8917\% and the original holdout rate is 35.3955\%. The increase is about 10.504 percentage points, of which approximately 3.587 points correspond to the change in the unweighted sign term and 6.917 points to a less negative weighting term. At prime 97 the weighted rate rises from 14.2857\% to 31.3725\%, a shift of 17.087 points; the sign term rises by 14.588 points and the weighting term by 2.499 points. The arithmetic origin of the shift is therefore not uniform across primes. A predictor that transports a single set of low-modulus survival rates is structurally vulnerable: it carries both the lower-domain selection effect and the lower-domain weighting effect into a population where neither need be stable.

\begin{figure}[htbp]\centering\includegraphics[width=.98\linewidth]{figures/survival_transport.pdf}
\caption{Eligible-incidence survival rates in the training, original holdout and new follow-up domains. These are finite-population ratios, not independent samples. The smallest late-stage training exposures are especially fragile for extrapolation.}\label{fig:transport}
\end{figure}

The symmetric decomposition by magnitude decade shows a specific support problem. At prime 71, comparing training to the original holdout, magnitude strata unrepresented in training account for 22.924\% of holdout eligible exposure; at prime 97 this increases to 36.765\%. For current-cost decades the unsupported holdout exposure is 45.669\% and 61.471\%, respectively. These exposure fractions quantify the support limitation separately for magnitude and for cost. Cost also depends on the preceding suppression primes. A model trained on the low interval cannot estimate stratum-specific rates for those unrepresented populations. It needs a fallback assumption or data from a broader training domain. The common-support mixture/within components can even offset one another, so an apparent net transport gap cannot be interpreted simply as a change in the mean size of the conductor.

\begin{table}[htbp]\centering\footnotesize
\begin{tabular}{llrrrr}\toprule
Prime & Partition & Mixture & Within & Unmatched & Unsupported mass (\%)\\\midrule
71 & Sign &0.502&10.002&0.000&0.000\\
71 & Magnitude decade &$-2.703$&2.445&10.762&22.924\\
71 & Cost decade &$-10.654$&$-0.076$&21.234&45.669\\
71 & Two-primary &0.755&9.749&0.000&0.000\\
71 & Suppression count &0.542&9.955&0.007&0.007\\\midrule
97 & Sign &3.793&13.293&0.000&0.000\\
97 & Magnitude decade &$-1.180$&3.266&15.000&36.765\\
97 & Cost decade &$-8.078$&$-0.423$&25.588&61.471\\
97 & Two-primary &4.811&12.276&0.000&0.000\\
97 & Suppression count &$-2.458$&18.271&1.275&4.902\\\bottomrule
\end{tabular}
\caption{Symmetric mixture decomposition from training to original holdout. Mixture, within and unmatched contributions are percentage points; they sum to the total rate shift (10.504 at 71, 17.087 at 97). The last column is the fraction of holdout eligible exposure in strata absent from training. Each row is a separate partition, not an independent causal contribution.}\label{tab:mixnew}
\end{table}

\section{The locally frozen follow-up}
\label{sec:followup}
The completed decomposition suggests two distinct improvements to the original prediction method. The first is to update the pooled rates using the observed higher-modulus domains rather than transporting the original low-domain calibration indefinitely. The second is to account for heterogeneity in conductor magnitude using strata that are observable at the conditioning cutoff. A comparison of the new stratified model with only the original M2 would confound the effect of additional training data with the effect of stratification. We therefore include both a pooled refit on the expanded training set and a stratified model fit to the same expanded data.

\subsection{Frozen design and estimand}
The archived design uses the first three populations in Table~\ref{tab:domains} for exploration and fitting, and fixes $(2\cdot10^9,3\cdot10^9]$ for evaluation, with primary cutoff 97, secondary cutoffs 67, 79 and 113, and absolute incidence-count error as the primary loss. The protocol records a local freeze of the feature definition, shrinkage value, code, training inputs and predictions before its original outcome run. Its hashes still match. A content hash does not independently establish creation time or blinding, so the freeze remains author-recorded rather than externally verified. The current retrospective review verifies input separation and arithmetic; it cannot recreate prospectivity after the outcomes are known. The complete workflow and preserved file identities are described in Appendix~\ref{app:reproduction}.

For each future prime $p$ let $r_p^{\mathrm{old}}=(h_p^{\mathrm{old}}+1)/(e_p^{\mathrm{old}}+2)$ be the original training rate and $r_p^{\mathrm{all}}=(h_p^{\mathrm{all}}+1)/(e_p^{\mathrm{all}}+2)$ the refit pooling the three previously observed disjoint intervals. Define the fixed magnitude feature $j(D)=\lfloor\log_{10}|D|\rfloor$, computed exactly by integer digit count. The new magnitude-specific conditional rate is
\[
 r_{p,j}^{\mathrm{M3}}=\frac{h_{p,j}^{\mathrm{all}}+32r_p^{\mathrm{all}}}{e_{p,j}^{\mathrm{all}}+32}.
\]
The archived protocol specifies shrinkage strength 32 and reports no parameter search on the follow-up outcomes. The review retains that value without retuning. When a magnitude stratum has no eligible training exposure, this reduces exactly to the pooled rate. The choice is a simple regularized estimator, not a fitted hierarchical Bayesian model or an assertion of a known sampling likelihood. The magnitude feature is fixed for every primitive character before the cutoff-47 conditioning population is generated. A cost or suppression-count feature at later cutoffs would depend on future signs and could introduce leakage if used without a correctly modeled latent transition. We did not use such features for prediction.

For every prefix incidence $(D,n)$ and every later prime, the factor is 1 if $p\mid n$ and otherwise the applicable model rate. Thus for each of the four models $M$, its endpoint expectation is
\[
 \widehat W_M(y)=\sum_{D:C_{47}(D)\le B}\ \sum_{\substack{A\le n\le B\\C_{47}(D)\mid n}}
 \prod_{47<p\le y}\left[\one_{p\mid n}+\one_{p\nmid n}r_{M,p,j(D)}\right].
\]
For M1 the rate is $1/2$ for all eligible primes; for M2-legacy it is $r_p^{\mathrm{old}}$; for M2-refit it is $r_p^{\mathrm{all}}$; and for M3 it is the displayed magnitude-specific rate. Grouping equal costs and magnitude decades in the prediction implementation preserves primitive-character multiplicity and does not change the expression. The predictor reads only the historical decomposition and the follow-up $(D,C_{47})$ list. It uses modulus divisibility available at the prefix. Although $D$ arithmetically determines every subsequent Kronecker sign, prediction uses only its magnitude decade and the prefix cost. The comparison assesses calibration of compressed survival rates on a deterministic population. Direct symbol evaluation already computes the outcomes, and the experiment measures no computational advantage over it. The model factors approximate conditional survival for a population, rather than specifying a joint distribution of character signs across different moduli. A single primitive character's sign at $p$ is the same for every one of its multiples, which is another reason the predicted union count and confidence intervals cannot be obtained by treating incidence events independently.

\subsection{Results}
The new prefix contains 455,389 distinct primitive characters and 1,622,623 incidences. The full outcome census matches these prefix counts exactly. Table~\ref{tab:followup} gives the complete frozen predictions and exact observations. M1 overpredicts all four endpoints and all three calibrated models underpredict all four. M3 has the smallest absolute error at each endpoint, including the primary endpoint 97. At 97 it predicts 366.4485 versus 394 observed, compared with 317.7929 for the pooled refit and 125.5100 for the original calibrated model. Its absolute error is 27.5515, a 63.85\% reduction from the pooled refit error of 76.2071. This comparison holds the expanded training population fixed, so it isolates the predictive difference between the prespecified pooled and magnitude-stratified estimators on this one new domain. It does not establish the causal effect of conductor magnitude or optimality of the shrinkage strength.
\begin{table}[htbp]\centering\small
\begin{tabular}{rrrrrr}\toprule
Cutoff & M1 & M2 legacy & M2 refit & M3 & Observed\\\midrule
67 & 111,628.94 & 70,889.11 & 77,591.84 & 79,006.69 & 80,841 \\
79 & 14,771.24 & 2,661.91 & 4,953.52 & 5,437.04 & 5,676 \\
97 & 1,933.84 & 125.51 & 317.79 & 366.45 & 394 \\
113 & 64.38 & 2.07 & 3.64 & 4.27 & 5 \\
\bottomrule\end{tabular}
\caption{Archived locally frozen follow-up, reproduced in this review on $(2\cdot10^9,3\cdot10^9]$. Models predict witness incidences conditional on the exact cutoff-47 population. Predictions are approximate; observed counts are exact.}\label{tab:followup}
\end{table}

\begin{figure}[htbp]\centering\includegraphics[width=.98\linewidth]{figures/holdout_predictions.pdf}
\caption{The four frozen predictors and actual follow-up incidence counts, on a logarithmic vertical scale. Counts decrease rapidly at later cutoffs; the primary comparison uses absolute count error at 97, not visual distance on this logarithmic plot.}\label{fig:predictionnew}
\end{figure}

\begin{table}[htbp]\centering\small
\begin{tabular}{rrrrr}\toprule
Cutoff & Legacy error & Refit error & M3 error & M3 vs refit reduction\\\midrule
67&9,951.89&3,249.16&1,834.31&43.55\%\\
79&3,014.09&722.48&238.96&66.93\%\\
97&268.49&76.21&27.55&63.85\%\\
113&2.93&1.36&0.73&46.57\%\\\bottomrule
\end{tabular}
\caption{Absolute errors of the three calibrated models; all signed errors are negative. The very sparse endpoint at 113 has only five actual incidences, so a large proportional error reduction is not alone strong evidence.}\label{tab:followerr}
\end{table}

At cutoff 67 the observed 80,841 incidences project onto 80,671 distinct moduli. At cutoffs 79, 97 and 113 the observed incidence and distinct counts coincide. These results do not authorize retrospectively switching the prediction target. At 113 the observed count is five, and differences of a few incidences can dominate percentage improvements. The first two larger endpoints and the prespecified primary endpoint are particularly useful because their exact counts expose calibration errors that cannot be attributed solely to the rounding of small predictions. The magnitude-stratified model still underpredicts this population; lower absolute error does not establish population-wide calibration.

\subsection{Character overlap and a retrospective support diagnostic}
\label{sec:overlap}
Disjoint modulus intervals do not imply disjoint primitive-character populations. A follow-up character was already represented in the historical union $[3,2\cdot10^9]$ exactly when $C_{47}(D)\le2\cdot10^9$. Of the follow-up's 455,389 signed discriminants, 271,562 (59.63\%) satisfy this condition. They contribute 1,438,796 of its 1,622,623 prefix incidences (88.67\%). The remaining 183,827 characters each contribute one incidence because $2\cdot10^9<C_{47}(D)\le3\cdot10^9$ leaves room for only the first multiple. This is a test of transport to new moduli with substantial character reuse, not a test based entirely on unseen characters. The numerical conductor count is 455,351: 38 absolute values occur with both signs. All character counts in this analysis distinguish those signs.

The review partitions the original predictions and outcomes by this pre-existing-support indicator without refitting the model. This diagnostic was chosen after the outcomes were available and is exploratory; it is not an additional frozen endpoint. Table~\ref{tab:origin} retains all four cutoffs. At the primary cutoff 97, previously represented characters contribute 278 incidences, compared with pooled and stratified predictions of 284.6312 and 284.1982. Previously absent characters contribute 116 incidences, compared with 33.1617 and 82.2503. The increase in the aggregate prediction therefore occurs mainly on the previously absent support, where underprediction remains substantial. This arithmetic attribution does not identify a causal effect of magnitude.

\begin{table}[htbp]\centering\small
\begin{tabular}{lrrrrr}\toprule
Character support & Cutoff & Observed & Pooled & M3 & M3 signed error\\\midrule
Previously represented & 67 & 69,736 & 69,112.79 & 69,110.75 & -625.25\\
 & 79 & 4,491 & 4,426.16 & 4,467.52 & -23.48\\
 & 97 & 278 & 284.63 & 284.20 & +6.20\\
 & 113 & 3 & 3.27 & 3.13 & +0.13\\
\midrule
Previously absent & 67 & 11,105 & 8,479.05 & 9,895.94 & -1,209.06\\
 & 79 & 1,185 & 527.36 & 969.52 & -215.48\\
 & 97 & 116 & 33.16 & 82.25 & -33.75\\
 & 113 & 2 & 0.37 & 1.14 & -0.86\\
\bottomrule\end{tabular}
\caption{Retrospective character-support diagnostic, selected after outcomes. Support refers to representation in $[3,2\cdot10^9]$ at cutoff 47. Entries are incidence counts; model values are rounded exact-rational evaluations. Signed error is prediction minus observed count. These subgroup endpoints were not part of the original freeze.}\label{tab:origin}
\end{table}

The subgroup comparison also prevents a stronger conclusion than the data support: at cutoff 67, the stratified predictor is slightly worse than the pooled refit among previously represented characters. At 97 and 113, both refitted predictors overpredict that subgroup despite underpredicting the total. Incidence counts add across the two character groups, whereas their projections onto moduli can overlap; at cutoff 67, eight moduli occur in both groups. The four cutoff outcomes are nested survivor populations, so improvement at all four is not four independent replications.

\subsection{Exploratory changes to the historical weighting}
The \href{https://github.com/nousentllc/riemann-hypothesis/blob/e25c9a05237f5002a32a49641aee9496d1220193/research/uriel/experiments/fm06-dirichlet-grh/reports/companion-revisions/reviews/batch2-2026-12-10/REVIEW.md}{archived second-stage review} proposed the following alternatives after the follow-up outcomes were known. At each prime, the character-domain variant replaces each pair of historical eligible and surviving incidence counts $(E,S)$ with the number of exposed and positive-sign characters $(K,H)$ in the same domain. A character represented in two historical domains contributes once to each domain in which it is exposed. The pooled alternative uses $(\sum H+1)/(\sum K+2)$. The stratified alternative applies the same magnitude decades and shrinkage strength 32 as M3, with this pooled rate as the shrinkage target. The prediction target remains the total number of follow-up incidences.

\begin{table}[htbp]\centering\small
\begin{tabular}{rrrrrr}\toprule
Cutoff & Observed & Frozen M3 & Char.-domain pooled & Char.-domain strat. & Hybrid\\\midrule
67 & 80,841 & 79,006.69 & 91,982.47 & 86,210.58 & 79,408.28\\
79 & 5,676 & 5,437.04 & 9,350.09 & 8,240.65 & 5,531.34\\
97 & 394 & 366.45 & 749.96 & 620.57 & 379.48\\
113 & 5 & 4.27 & 6.90 & 5.51 & 3.99\\\bottomrule
\end{tabular}
\caption{Retrospective weighting comparison. The hybrid uses frozen M3 on previously represented characters and the character-domain stratified rate on previously absent characters. Only the M3 column comes from the original design. All columns target incidence totals.}\label{tab:weightab}
\end{table}

At cutoff 97, character-domain stratification increases absolute error from 27.55 to 226.57. Its predicted 95.29 incidences on previously absent characters approach the observed 116 more closely than M3's 82.25, but it predicts 525.29 on previously represented characters against 278 observed. The post hoc hybrid yields 379.48 at 97. The subgroup signed errors $+6.20$ and $-20.71$ partially cancel, leaving an aggregate error of $-14.52$. At 113 its absolute error increases to 1.015 from M3's 0.728. A superiority claim for this hybrid would require a new test specified before outcomes.

\section{Implications, limitations and further tests}
The completed decomposition supports three connected observations rather than a single universal mechanism. First, selected primitive characters do not always have a one-half positive-sign rate at the next prime. Second, the incidence measure can amplify or offset deviations, and the weighting component accounts for much of the deviation at prime 71 in the original holdout. Third, the mixture and support of primitive characters change as the domain expands, making the original calibration transport problem concrete. The new holdout gives evidence that a fixed magnitude stratification can improve on a pooled refit, though it does not identify which other features would add predictive value. Selected-character sign deviations, weighting and changing composition are properties of the deterministic finite populations under the stated conditioning, not three mutually exclusive causal hypotheses. A probability assignment over them would therefore be misleading.

A natural next test is a blocked prospective sequence of further disjoint modulus intervals using a frozen magnitude model and a clearly specified retraining policy. For a static predictor, all parameters must remain fixed across those intervals; for a sequential adaptive predictor, define in advance when each previously observed interval is admitted to training and test only on the next one. This would distinguish genuine predictive transport from improvement obtained simply by using progressively more observations from neighboring scales. An ablation should compare pooled refits and the same training data with and without magnitude stratification, and separately test a prespecified fixed-prefix cost feature. A predictor that relies on post-47 observed survival to recompute future strata must be treated as a different conditional prediction task. The magnitude model's persistent underprediction suggests that further within-stratum dependence or unsupported population composition may matter, but the present experiment cannot adjudicate all such explanations.

There is also an analytic research direction. The exact cost identity expresses the population as a sum of arithmetic floor functions over primitive characters, whose dependence on the small-prime Kronecker pattern is explicit. For a fixed finite set of primes, one can study signed discriminants in residue classes under squarefree conditions; reciprocity supplies the local sign constraints. Passing from an unweighted discriminant census to a weighted incidence count involves the additional factors $w_C(A,B)$ and exclusions from divisibility by the next prime. Even if an asymptotic sign theorem holds on a suitably uniform discriminant population, its implications for this cost-weighted and prefix-selected tail need a separate uniformity analysis. The original Bach--Huelsbergen extremal conjecture and average generating-threshold question concern a different limit from this finite conditional witness-count experiment. We do not claim to disprove either. Pollack's mean-value results for least nonresidues and prime-modulus generation \cite{pollack}, and Martin--Pollack's character-average results \cite{mp}, are useful comparators but average over different mathematical populations. Burthe's treatment of the maximum least character nonresidue \cite{burthe} clarifies why averaging characters and averaging their maxima over moduli do not commute.

Finally, the large-domain counts are bounded exact-integer computations under an implemented classical discriminant correspondence. The alternate wheel shares its sign and squarefree routines with the principal enumerator. The separate radicand sweep agrees on the complete follow-up prefix and the independent rate calculation agrees on every frozen endpoint. Both routes use the same mathematical characterization of fundamental discriminants. External execution and specialist review would test a separate source of error. No confidence interval or p-value is inferred from the deterministic counts without a defensible stochastic model over arithmetic populations. The study supplies finite empirical evidence and an auditable prediction comparison. It provides neither an asymptotic distribution theorem nor an end-to-end Lean certificate, and it has not undergone external peer review.

\section{Conclusion}
The archived fair-coin rank null overpredicts the observed cutoff-97 finite tail by more than a factor of 20. Exact finite-population identities show why selected-character signs and incidence-weighted survival are different quantities, and the measured decomposition varies across primes and modulus ranges. On the author-recorded locally frozen follow-up, magnitude stratification reduces primary absolute count error by 63.85\% relative to a pooled refit on the same training data, while all calibrated models underpredict the aggregate endpoints. Retrospective exact-rational checks preserve those numerical conclusions. The follow-up also reuses many primitive characters, and a post-outcome diagnostic locates the principal predictive gain in previously unrepresented character support. At cutoff 97, M3 overpredicts the represented-character subgroup by 6.20 incidences and underpredicts the previously absent subgroup by 33.75. Character-disjoint evaluation would test transport to a different population. The evidence supports these finite predictive statements without deciding an asymptotic conjecture or establishing complete group generation.

\appendix
\section{Audit tables for the sequential survival process}
The four domains are the original training interval (0), retrospective interval (1), historical holdout (2), and new holdout (3). In the tables, $K$ is the number of distinct exposed primitive characters, $H$ counts positive signs among those characters, $E$ counts eligible character--modulus incidences, and $S$ counts surviving eligible incidences. The exact identities for sign selection and weighting are recoverable from these four integers at every stage. The eligible risk set excludes moduli divisible by the new prime. Zero exposure is not evidence of a zero survival probability; the corresponding fraction is undefined. The full stratum-level counts and the symmetric mixture decomposition are supplied electronically.
\begin{table}[!htbp]\centering\small
\begin{tabular}{rrrrrrr}\toprule $p$ & $K$ & $H$ & $E$ & $S$ & $H/K$ (\%) & $S/E$ (\%)\\\midrule
53 & 16,170 & 7,492 & 84,754 & 36,381 & 46.33 & 42.93 \\
59 & 7,799 & 3,543 & 37,515 & 16,611 & 45.43 & 44.28 \\
61 & 3,651 & 1,615 & 16,800 & 7,687 & 44.23 & 45.76 \\
67 & 1,666 & 733 & 8,000 & 3,564 & 44.00 & 44.55 \\
71 & 759 & 327 & 3,692 & 919 & 43.08 & 24.89 \\
73 & 332 & 137 & 950 & 391 & 41.27 & 41.16 \\
79 & 144 & 55 & 399 & 129 & 38.19 & 32.33 \\
83 & 57 & 25 & 133 & 62 & 43.86 & 46.62 \\
89 & 25 & 11 & 62 & 35 & 44.00 & 56.45 \\
97 & 11 & 3 & 35 & 5 & 27.27 & 14.29 \\
101 & 3 & 2 & 5 & 4 & 66.67 & 80.00 \\
103 & 2 & 0 & 4 & 0 & 0.00 & 0.00 \\
\bottomrule\end{tabular}
\caption{Exact sequential risk sets and descriptive percentages, domain 0.}
\end{table}
\begin{table}[!htbp]\centering\small
\begin{tabular}{rrrrrrr}\toprule $p$ & $K$ & $H$ & $E$ & $S$ & $H/K$ (\%) & $S/E$ (\%)\\\midrule
53 & 176,642 & 85,399 & 1,157,817 & 517,486 & 48.35 & 44.69 \\
59 & 88,775 & 42,275 & 535,584 & 242,938 & 47.62 & 45.36 \\
61 & 43,646 & 20,514 & 247,673 & 113,919 & 47.00 & 46.00 \\
67 & 21,172 & 9,735 & 118,253 & 53,066 & 45.98 & 44.87 \\
71 & 10,026 & 4,683 & 54,829 & 18,093 & 46.71 & 33.00 \\
73 & 4,822 & 2,140 & 18,713 & 8,010 & 44.38 & 42.80 \\
79 & 2,198 & 984 & 8,170 & 3,163 & 44.77 & 38.71 \\
83 & 1,002 & 426 & 3,244 & 1,403 & 42.51 & 43.25 \\
89 & 434 & 177 & 1,420 & 657 & 40.78 & 46.27 \\
97 & 182 & 74 & 663 & 183 & 40.66 & 27.60 \\
101 & 74 & 36 & 184 & 91 & 48.65 & 49.46 \\
103 & 36 & 9 & 90 & 11 & 25.00 & 12.22 \\
107 & 10 & 5 & 13 & 7 & 50.00 & 53.85 \\
109 & 5 & 2 & 7 & 4 & 40.00 & 57.14 \\
113 & 2 & 1 & 4 & 3 & 50.00 & 75.00 \\
\bottomrule\end{tabular}
\caption{Exact sequential risk sets and descriptive percentages, domain 1.}
\end{table}
\clearpage
\begin{table}[!htbp]\centering\small
\begin{tabular}{rrrrrrr}\toprule $p$ & $K$ & $H$ & $E$ & $S$ & $H/K$ (\%) & $S/E$ (\%)\\\midrule
53 & 357,093 & 174,291 & 1,486,970 & 673,593 & 48.81 & 45.30 \\
59 & 181,065 & 87,199 & 697,649 & 319,749 & 48.16 & 45.83 \\
61 & 90,182 & 42,876 & 326,828 & 151,296 & 47.54 & 46.29 \\
67 & 44,275 & 20,635 & 156,949 & 70,974 & 46.61 & 45.22 \\
71 & 21,260 & 9,922 & 73,303 & 25,946 & 46.67 & 35.40 \\
73 & 10,194 & 4,641 & 26,782 & 11,670 & 45.53 & 43.57 \\
79 & 4,764 & 2,175 & 11,924 & 4,822 & 45.65 & 40.44 \\
83 & 2,228 & 952 & 4,953 & 2,138 & 42.73 & 43.17 \\
89 & 966 & 421 & 2,165 & 1,008 & 43.58 & 46.56 \\
97 & 430 & 180 & 1,020 & 320 & 41.86 & 31.37 \\
101 & 187 & 81 & 327 & 148 & 43.32 & 45.26 \\
103 & 80 & 27 & 147 & 31 & 33.75 & 21.09 \\
107 & 30 & 10 & 35 & 12 & 33.33 & 34.29 \\
109 & 10 & 5 & 12 & 7 & 50.00 & 58.33 \\
113 & 5 & 1 & 7 & 3 & 20.00 & 42.86 \\
\bottomrule\end{tabular}
\caption{Exact sequential risk sets and descriptive percentages, domain 2.}
\end{table}
\begin{table}[!htbp]\centering\small
\begin{tabular}{rrrrrrr}\toprule $p$ & $K$ & $H$ & $E$ & $S$ & $H/K$ (\%) & $S/E$ (\%)\\\midrule
53 & 446,861 & 218,826 & 1,578,668 & 719,212 & 48.97 & 45.56 \\
59 & 227,511 & 110,073 & 745,338 & 343,301 & 48.38 & 46.06 \\
61 & 113,848 & 54,476 & 351,194 & 163,293 & 47.85 & 46.50 \\
67 & 56,253 & 26,407 & 169,336 & 76,948 & 46.94 & 45.44 \\
71 & 27,156 & 12,751 & 79,417 & 28,862 & 46.95 & 36.34 \\
73 & 13,109 & 6,009 & 29,801 & 13,117 & 45.84 & 44.02 \\
79 & 6,157 & 2,780 & 13,397 & 5,471 & 45.15 & 40.84 \\
83 & 2,850 & 1,258 & 5,621 & 2,469 & 44.14 & 43.92 \\
89 & 1,273 & 555 & 2,497 & 1,153 & 43.60 & 46.18 \\
97 & 568 & 237 & 1,168 & 382 & 41.73 & 32.71 \\
101 & 246 & 97 & 392 & 166 & 39.43 & 42.35 \\
103 & 98 & 35 & 166 & 41 & 35.71 & 24.70 \\
107 & 36 & 14 & 43 & 18 & 38.89 & 41.86 \\
109 & 14 & 9 & 18 & 11 & 64.29 & 61.11 \\
113 & 9 & 3 & 11 & 5 & 33.33 & 45.45 \\
\bottomrule\end{tabular}
\caption{Exact sequential risk sets and descriptive percentages, domain 3.}
\end{table}
\clearpage

\section{Reproduction and retrospective review scope}
\label{app:reproduction}
This appendix distinguishes three objects: the historical experiment, the preserved manuscript baseline, and the computations performed for the present review. Reexecuting known outcomes does not constitute a new prospective test. No Lean proof export or all-order generation campaign was run for this review.

\subsection{Frozen inputs and data schema}
The six entries in \path{evidence/prospective/FREEZE-SHA256SUMS} bind the original enumerator, predictor, training decomposition, protocol, prefix list and predictions. All six still match. The supplement retains the 17 statistical evidence files and their original byte identities. The original filenames and column names are retained for byte-level comparison.

In particular, \texttt{conductors}, \texttt{exposed\_conductors} and \texttt{positive\_conductors} count signed-discriminant characters, exposed characters, and positive signs among exposed characters. They do not count distinct numerical values of $|D|$. The main text uses primitive-character terminology throughout. The follow-up prefix has 455,389 signed discriminants, 455,351 distinct absolute conductors and 1,622,623 character--modulus incidences. A modulus can receive multiple character incidences, and distinct-modulus projections of character subgroups need not be disjoint.

The original transport implementation and its text receipts were recovered from the pinned repository commit \nolinkurl{6e47bb2532619acfaf7814e3e7153d6a4c905f36}. The recovered files, their Git identities and their original SHA-256 manifest are supplied in the historical transport directory identified in the supplementary README. This adds accessible support for the original transport comparison without altering the later local freeze. The complete historical rank-null census underlying the M0 value remains an externally linked, archived result; it was not reexecuted in this review.

\subsection{What was executed}
The C++17 enumerator was compiled with assertions enabled. The historical domains through $2\cdot10^9$, the follow-up prefix and the follow-up outcomes through $3\cdot10^9$ were reexecuted in separate directories. Both full censuses were also repeated with the alternate wheel ending at 17. The historical decomposition and census, follow-up prefix, follow-up decomposition and census were byte-identical to their archived counterparts. The sixteen predictions from the original binary64 script reproduced exactly in the recorded environment. The original transport code was separately recompiled and run on the training, retrospective and first-holdout intervals: all 45 prime rows matched their integer receipts, the frozen training-rate integers matched, and the recorded long-double predictions matched within the original stated numerical tolerance.

The review independently reassembled 1,212 decomposition rows, checked 60 domain--prime transitions, reconciled all five marginal partitions and verified 195 symmetric mixture identities with rational arithmetic. A second prediction evaluator groups the prefix incidences by magnitude decade and divisibility mask for the fifteen primes from 53 through 113. Every fitted rate is rational, so each of the sixteen endpoint expectations can be summed exactly using integer numerators and denominators. No future character sign enters that calculation. The largest difference from the original sequential binary64 accumulation is $1.285\cdot10^{-6}$ incidences, rounded upward; every value agrees at four displayed decimal places. Exact fractions and decimal renderings are retained, rather than treating binary64 agreement as mathematical exactness.

A separately implemented Python control constructs fundamental discriminants from squarefree signed integers and evaluates odd-prime symbols by modular exponentiation. On the complete domain through $10^6$ it matches the C++ census at every reported endpoint. Conditional on the full supplied follow-up prefix, that route also reconstructs all follow-up endpoint incidences and distinct-modulus counts. Its support-overlap diagnostic is post-outcome exploratory analysis. The complete-domain control and conditional transition check address different risks: the latter cannot detect a character absent from the supplied prefix.

\subsection{Full-cap check from squarefree radicands}
A separate implementation enumerates signed squarefree radicands $m$ with $1\le|m|\le3\cdot10^9$. It forms $D=m$ when $m\equiv1\pmod4$ and $D=4m$ otherwise, omitting $D=1$. For odd $p$ one has $(D/p)=(m/p)$. If $p\,|m|>3\cdot10^9$ and $(m/p)=-1$, then $C_{47}(D)>3\cdot10^9$ for $p\le47$, so the radicand can be discarded. The implementation applies this necessary bound in contiguous blocks, computes the exact remaining prefix costs using Euler's criterion and the symbol at 2, and rejects radicands divisible by a prime square. It reads no archived support. The resulting 547,657 signed characters have $C_{47}\le3\cdot10^9$. Restricting their multiples to the follow-up interval gives precisely the 455,389 archived $(D,C_{47})$ pairs.

Separate code recomputes the prime-by-prime survivor counts by constructing square residues modulo each odd prime. For all four domains, it matches every historical or follow-up total and magnitude-decade risk-set row, including implicit zeros (660 domain--prime--stratum cells). It reproduces the census projections, the 16 frozen model-by-endpoint predictions with exact rational expectations, and the post-outcome subgroup and weighting results. The full-cap check addresses omissions that a conditional-prefix replay cannot detect. These independent implementations share the underlying arithmetic criterion and the internal AI-assisted review setting.

\subsection{Commands and resource boundaries}
Run from the extracted package root. The first command checks the preserved freeze. Each subsequent audit requires a new output directory and leaves the original evidence unchanged:
\begin{verbatim}
sha256sum -c evidence/prospective/FREEZE-SHA256SUMS
python3 -B checks/replay_review.py \
  --output verification/new-replay --alternate-wheel
python3 -B checks/review_statistics.py \
  --output verification/new-exact \
  --small-census verification/new-replay/small/census-summary.csv
python3 -B checks/replay_legacy_transport.py \
  --output verification/new-legacy
\end{verbatim}
The full-cap check and its rank controls can be run from the same root. Supply a fresh scratch directory in place of \path{RUN}. The supplementary Python evaluator uses NumPy.
\begin{verbatim}
g++ -O3 -std=c++17 referee/checks/radicand_support.cpp \
  -o RUN/radicands
RUN/radicands 3000000000 > RUN/cumulative-prefix.csv
python3 -B referee/checks/independent_census.py \
  RUN/cumulative-prefix.csv . RUN/independent-census.json
python3 -B referee/checks/rank_controls.py > RUN/rank-controls.json
\end{verbatim}
The reference outputs are in \path{referee/results/}. The original numerical replay scripts use Python 3.10 or later and a C++17 compiler. The runner uses POSIX resource controls and bounds each census subprocess by 60 CPU seconds, 90 wall-clock seconds and 1.5 GB of address space. Those are execution guards, not portable performance guarantees. The largest bit-vector uses approximately 375 MB before other process memory. The original reproduction environment used Python 3.12.16 and GCC 14.2.0 on GNU/Linux x86-64. Actual commands, exit codes, elapsed times and hashes are recorded under \path{verification/}; timings from this review are not comparative performance benchmarks.

The original \path{checks/analyze_decomposition.py} writes derived outputs relative to its containing package. The new replay runner therefore executes it only in a disposable reproduction tree. The original predictor and enumerator are preserved unchanged because they are part of the freeze. Revised figures can be regenerated with \path{python3 checks/render_review.py}, using Matplotlib and the exact-review outputs. The editable manuscript is built by \texttt{python3 build.py --output build} with TeX Live; the README documents the dependencies and package layout.

\subsection{Prospective status and remaining limits}
The archived protocol specifies generation of the cutoff-47 prefix before outcome evaluation and prohibits post-47 signs as predictor inputs. Source inspection and current execution confirm that input separation. The preserved hashes bind file contents; they cannot independently certify historical creation times, unobserved earlier analyses or blinding. This review supplies retrospective numerical corroboration and editorial correction, while retaining the original author's account of the local freeze.

The results concern quadratic obstructions on four finite modulus intervals. The earlier wheel replays, the supplied-prefix check and the independent full-cap sweep have different coverage. Their agreement supports the reported integer census and conditional model comparison. The historical full-domain rank-null run, asymptotic predictions, odd-order obstructions and external peer review have separate evidence requirements.

\section*{Author contributions and disclosures}
Justin Candler directed the research, made the scientific and editorial decisions, and takes responsibility for the claims and attribution. Uriel (ChatGPT) assisted with derivations, software, numerical checks, source verification, editing and typesetting. A separate session of the same AI model examined the manuscript and original evidence. The computational review used separately implemented C++ and Python programs to enumerate squarefree radicands, rebuild historical exposure counts, check the supplied prefix and evaluate frozen predictions and exploratory weighting comparisons. The prespecified protocol was recorded locally by the author. This preprint has not undergone external specialist peer review.

\paragraph{Funding and competing interests.} This research received no external funding. The author declares no competing interests.

\paragraph{Data and code availability.} The accompanying supplement contains the editable manuscript, computational methods, input data, numerical results, verification instructions and checksums. The archived code and inputs support reproduction of the finite census and prediction comparisons. The full-domain historical rank-null calculation has separate archived evidence.


\begingroup
\small
\begin{thebibliography}{99}
\setlength{\itemsep}{0.2em}
\setlength{\parskip}{0pt}
\bibitem{bh} E. Bach and L. Huelsbergen, Statistical evidence for small generating sets, \emph{Mathematics of Computation} 61 (1993), 69--82. \url{https://doi.org/10.1090/S0025-5718-1993-1195432-5}.
\bibitem{dav} H. Davenport, revised by H. L. Montgomery, \emph{Multiplicative Number Theory}, 3rd ed., Graduate Texts in Mathematics 74, Springer, 2000.
\bibitem{mp} G. Martin and P. Pollack, The average least character non-residue and further variations on a theme of Erd\H{o}s, \emph{Journal of the London Mathematical Society} 87 (2013), 22--42. \url{https://doi.org/10.1112/jlms/jds036}.
\bibitem{w03} J. Candler, \src{bach-huelsbergen/versions/w03-w05/Report.tex}{Minimal Obstruction Moduli for Small Generating Sets}, 8 December 2026; Git blob \nolinkurl{a16eda240ac0ff9fc4a2bdf1f193e263bbcb5003}.
\bibitem{w04} J. Candler, \src{continuation-2026-12-09/README.md}{Enumeration through one hundred billion and supporting computations}, 9 December 2026. Aggregate run \run{48247492748}; \src{continuation-2026-12-09/records-through-1e11.csv}{24-record CSV}.
\bibitem{w07} J. Candler, \src{reports/technical/W07-Conductor-Classification-v1.0.0/Report.tex}{Primitive Dirichlet Characters of Odd Prime Order}, v1.0.0; independent conductor-proof checks \run{48276342572} and \run{48277289764}.
\bibitem{w08} J. Candler, \src{continuation-2026-12-09/REPORT.md}{Character obstructions, finite-tail deviations, and a shorter sharp-bound certificate}, 9 December 2026; Git blob \nolinkurl{79adf1ea3b33b420bc77e5f2c831133890ef4975}.
\bibitem{w10} J. Candler, \src{continuation-2026-12-09/W10/REPORT.md}{Frozen transport and global wild-prime lowering}, 9 December 2026; Git blob \nolinkurl{bfe154736b63e369f2d30f26a12154f22b44dacb}. \src{continuation-2026-12-09/W10-W08-frozen-protocol.md}{Pre-test protocol}.
\bibitem{burthe} R. J. Burthe, Upper bounds for least witnesses and generating sets, \emph{Acta Arithmetica} 80 (1997), 311--326. \url{https://doi.org/10.4064/aa-80-4-311-326}.
\bibitem{pollack} P. Pollack, The average least quadratic nonresidue modulo $m$ and other variations on a theme of Erd\H{o}s, \emph{Journal of Number Theory} 132 (2012), 1185--1202. \url{https://doi.org/10.1016/j.jnt.2011.12.015}.
\end{thebibliography}
\endgroup
\end{document}